\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype}
\usepackage[margin=27mm,top=27mm,bottom=25mm,headheight=15pt]{geometry}
\usepackage{xcolor,fancyhdr}
\definecolor{ink}{HTML}{133D51}
\definecolor{teal}{HTML}{07645F}
\usepackage[colorlinks=true,urlcolor=teal,linkcolor=teal,citecolor=teal,
pdftitle={A quadric fibration and A1-connected components}]{hyperref}
\newcommand{\A}{\mathbb A}
\newcommand{\CC}{\mathbb C}
\newcommand{\PP}{\mathbb P}
\newcommand{\OO}{\mathcal O}
\newcommand{\LL}{\mathcal L}
\newcommand{\Nis}{\mathrm{Nis}}
\newcommand{\comp}{\pi_0^{\A^1}}

\newcommand{\GG}{\mathcal G}
\newcommand{\Pic}{\operatorname{Pic}}
\newcommand{\Spec}{\operatorname{Spec}}
\newcommand{\coker}{\operatorname{coker}}
\newcommand{\partitle}[1]{\par\medskip{\large\sffamily\bfseries\color{ink}#1}\par\nobreak\smallskip}
\newcommand{\tagline}[1]{\textbf{\color{teal}#1}\enspace}
\begin{document}

{\LARGE\bfseries\color{ink} Quadric fibration and $\A^1$-connected components\par}
{\bfseries\color{ink} with an introduction by Neeraj Deshmukh\footnote{Department of Mathematics, Boyd Research and Education Center, University of Georgia, Athens, GA 30602,
USA.\\
\texttt{email:\,neeraj.deshmukh@uga.edu}}}
\medskip

{\bfseries\color{ink} Abstract.}\\
In this note, developed primarily by ChatGPT Astra 6.3, we present an example of 
a smooth projective complex fourfold for which the $\A^1$-homotopy sheaf $\pi_0^{\A^1}$ is not $\A^1$-invariant.

\medskip

\partitle{0. Introduction}

Let $\operatorname{Sm}_k$ denote the category of smooth schemes over a field $k$, equipped with the Nisnevich topology. Let $\mathcal H(k)$ denote the Morel--Voevodsky $\A^1$-homotopy category of spaces on this site, and let $\mathcal H_\bullet(k)$ denote its pointed counterpart. 
Objects in these categories are called motivic spaces (respectively, pointed motivic spaces).
For a space $F$, its sheaf of $\A^1$-connected components is
\[
 \pi_0^{\A^1}(F)
   :=a_{\Nis}\big(Y\longmapsto [Y,F]_{\A^1}\big),
\]
where $a_{\Nis}$ denotes Nisnevich sheafification and the brackets denote morphisms in $\mathcal H(k)$. For a pointed space $(F,f)$ and $i\geq1$, define
\[
 \pi_i^{\A^1}(F,f)
   :=a_{\Nis}\big(Y\longmapsto
       [S_s^i\wedge Y_+,(F,f)]_{\A^1}\big).
\]
Here $Y_+$ is $Y$ with a disjoint base point, $S_s^i$ is the simplicial $i$-sphere, and the brackets in this formula denote morphisms in $\mathcal H_\bullet(k)$, with pointedness understood. Thus $\pi_0^{\A^1}(F)$ is a sheaf of sets, while $\pi_i^{\A^1}(F,f)$ is a sheaf of groups for $i\geq1$, abelian for $i\geq2$. These formulas define the associated sheaves, not necessarily their sections on $Y$ before sheafification. For a smooth scheme $X$, we apply the same definitions to its represented space, choosing a base point $x\in X(k)$ for the higher homotopy sheaves.

In \cite{morel}, Morel proved that the $\A^1$-homotopy sheaves $\pi_i^{\A^1}$ are $\A^1$-invariant for $i\geq 1$.
Recall that a sheaf of spaces $F:(\operatorname{Sm}_k)^{\text{op}}_{\text{Nis}} \rightarrow \text{Spaces}$
is said to be $\A^1$-invariant, if for any $Y\in \operatorname{Sm}_k$, the projection map
$Y\times \A^1\rightarrow Y$, induces a homotopy equivalence,
\[F(Y)\simeq F(Y\times \A^1).\]

He further conjectured that this $\A^1$-invariance also holds when $i=0$, i.e, 
for $\pi_0^{\A^1}$, which is also called the sheaf of $\A^1$-connected components. Ayoub in \cite{ayoub-counterexamples}, constructed an example of a motivic space
whose $\pi_0^{\A^1}$ is not $\A^1$-invariant, thus, settling the this conjecture.

Before this, several authors proved positive cases of the conjecture in the case of representable motivic spaces, i.e, objects in $\operatorname{Sm}_k$.
Wendt's computation establishes $\A^1$-invariance of $\pi_0^{\A^1}$ for smooth split toric varieties
\cite{wendt-toric}. Choudhury proved it for motivic $H$-groups and their pointed
homogeneous spaces over an infinite perfect field \cite{choudhury-h-spaces}.
Elmanto--Kulkarni--Wendt proved $\A^1$-invariance of
$\pi_0^{\A^1}(B_{\mathrm{\acute et}}G)$ for connected reductive groups $G$ over
fields of characteristic zero \cite{elmanto-kulkarni-wendt}.
For reductive groups themselves, Balwe--Hogadi--Sawant proved that
$\pi_0^{\A^1}(G)$ is strongly $\A^1$-invariant for every reductive group $G$
over a perfect field \cite{balwe-hogadi-sawant-groups}.

For surfaces, Balwe--Hogadi--Sawant proved $\A^1$-invariance of
$\pi_0^{\A^1}$ for proper non-uniruled surfaces over a perfect field
\cite{balwe-hogadi-sawant-schemes}, and Balwe--Sawant established it for all
smooth projective surfaces over algebraically closed fields of characteristic
zero \cite{balwe-sawant-surfaces}. Choudhury--Mandal--Roy prove the smooth
affine complex surface case in their preprint \cite{choudhury-mandal-roy}.
Pawar proved $\A^1$-invariance for certain blow-ups along smooth curves of
smooth projective threefolds admitting a $\PP^1$-fibration over a smooth
proper $\A^1$-rigid or non-uniruled surface over a perfect field
\cite{pawar-threefolds}.

Given this context, the question of whether $\A^1$-invariance of $\pi_0^{\A^1}$ holds for smooth $k$-schemes is relevant. Ayoub's counterexample in \cite{ayoub-counterexamples} provides a motivic space rather than a scheme.
His construction uses a Milnor $K$-theoretic complex on a singular
surface embedded in a smooth proper $\A^1$-discrete variety of
dimension at least three. The obstruction arises from the Picard
functor of a cuspidal exceptional curve. In this note, ChatGPT Astra 6.3 proposes a smooth complex fourfold whose $\pi_0^{\A^1}$ is not $\A^1$-invariant.

\textbf{Disclaimer.} This introduction is human-generated with inputs from ChatGPT Astra. The rest of the aritcle is AI-generated using
ChatGPT Astra 6.3 with the max effort setting.
\newpage
{\LARGE\bfseries\color{ink} The Counterexample}
\medskip

\tagline{Theorem.} There is a smooth projective integral fourfold $X$ over $\CC$ and a smooth affine integral threefold $U$ over $\CC$ such that the Nisnevich sheaf
\[
    F=\comp(X)=a_{\Nis}\big(V\longmapsto [V,X]_{\A^1}\big)
\]
admits a section $\gamma\in F(U\times\A^1)$ with $i_0^*\gamma\ne i_1^*\gamma$ in $F(U)$, where $i_c(u)=(u,c)$. Thus $\gamma$ cannot be pulled back from $U$, so $F$ fails $\A^1$-invariance.

In fact, for a point $o\in U(\CC)$, the sections $\gamma_c=i_c^*\gamma$ agree on $U\setminus\{o\}$ but the map
\[
             \CC\longrightarrow F_{(U,o)},\qquad c\longmapsto (\gamma_c)_o
\]
is injective. Here $F_{(U,o)}$ is the Nisnevich stalk on $U$ at $o$.

This draft proposes a counterexample to the representable case of Morel's conjecture \cite[Conjecture~1.12]{morel}: representability refers to the input scheme $X$. The construction uses a quartic cone in the spirit of Ayoub's examples \cite{ayoub-counterexamples,ayoub-connexite}, independently of their non-invariance assertions. The main proof separates cokernel modules by a length calculation; Appendix~A gives the corresponding local Picard obstruction.

\partitle{1. A detector for genuine motivic components}
Fix an elliptic curve $E/\CC$ and $e\in E(\CC)$. For a smooth complex scheme $V$ and a map $\rho:V\to E$, put
\[
    D_\rho=V_{\mathrm{sm}(\rho)}\times_E\{e\},
\]
where $V_{\mathrm{sm}(\rho)}$ is the open on which $\rho$ is smooth. Let $\mathbf{Pic}(D)$ be the \emph{groupoid} of line bundles and isomorphisms on $D$. Define a presheaf of spaces by taking the nerves of the groupoids
\[
    \GG(V)=\coprod_{\rho:V\to E}\mathbf{Pic}(D_\rho).
\]
For any morphism $g:V'\to V$ of smooth complex schemes, the chain rule gives a morphism $D_{\rho g}\to D_\rho$. Indeed surjectivity of $d(\rho g)$ implies surjectivity of $d\rho$ at the image, and the source and target of $\rho$ are smooth. Pullback of line bundles, with its canonical composition isomorphisms, gives the required functoriality. For \'etale $g$ we have equality $D_{\rho g}=V'\times_V D_\rho$.

\tagline{Locality.} The last equality and descent for morphisms and line bundles give Nisnevich descent for $\GG$. As a $1$-truncated sheaf of spaces it also has hyperdescent. Every map $V\times\A^1\to E$ factors through $V$: its restriction to each closed fibre extends to $\PP^1$ by properness and is constant since $E$ has no rational curves. It therefore agrees with the pullback of its restriction at zero, by reducedness of $V\times\A^1$ and separatedness of $E$.

For the projection $p$ we have $D_{\rho p}=D_\rho\times\A^1$. Since $D_\rho$ is smooth, its Picard group is homotopy invariant by the identification with $\mathrm{CH}^1$ and homotopy invariance for Chow groups. Its units are also unchanged by adjoining a variable. These assertions control the isomorphism classes and automorphism groups of line bundles, respectively, so pullback is an equivalence of Picard groupoids. Thus $\GG$ is motivically local.

\tagline{Detecting equality.} For a smooth $X$ with map $\pi:X\to E$, a line bundle $\mathcal N$ on $D_\pi$ gives, by Yoneda and motivic locality, a natural map
\[
       [V,X]_{\A^1}\longrightarrow [V,\GG]_{\A^1}=\pi_0\GG(V).
\]
For an actual map $u:V\to X$ this sends $u$ to the pair consisting of $\pi u$ and the pullback of $\mathcal N$ to $D_{\pi u}$. Sheafification gives
\[
                  \comp(X)\longrightarrow a_{\Nis}\pi_0\GG .
\]
If two actual maps over $\rho$ agree in $\comp(X)(V)$, their detected line bundles become isomorphic after a Nisnevich cover $\{V_j\to V\}$, on the entire smooth fibre $D_{\rho|V_j}$ of each member. Here we use that two presheaf sections have equal images in the associated sheaf precisely when they agree locally. The cover is of the \emph{ambient scheme $V$}, including points omitted from $D_\rho$; local isomorphism on an arbitrary cover of $D_\rho$ would not suffice.

\partitle{2. A smooth projective fourfold and its test scheme}
Choose a line bundle $\LL$ on $E$ and $\sigma\in H^0(E,\LL^{\otimes 2})$ with reduced zero divisor containing $e$. For instance, choose a double cover $E\to\PP^1$ unramified at $e$, and choose distinct unramified values $0$ and $\infty$ with $e$ above $0$. Pull back $\OO(1)$ and the product of the two homogeneous coordinates.

In the bundle of lines $\PP_E(\OO_E\oplus\LL^{\oplus 4})$, write $[\lambda:M]$ for the coordinates with $M$ a $2\times2$ matrix of $\LL$-valued entries. Put
\[
      X=\{[\lambda:M]\mid \det M=\sigma\lambda^2\},
      \qquad \pi:X\longrightarrow E.
\]
Both sides of the equation take values in $\OO(2)\otimes\pi^*\LL^{\otimes 2}$, with $\pi$ also denoting the ambient projection.

In a local trivialization, on the punctured affine cone of the projective bundle, some cofactor derivative is nonzero whenever $M\ne0$. At $M=0$ one has $\lambda\ne0$ and a simple zero of $\sigma$, so the derivative along the base is nonzero. Smoothness descends along the scalar torsor, proving that $X$ is a smooth projective fourfold. All fibres are geometrically integral three-dimensional quadrics of rank four or five. Since a component of this hypersurface has dimension four and cannot be contained in a fibre, integrality of the generic fibre implies integrality of $X$. The total space is smooth over $\CC$, but $\pi$ has singular fibres at the zeros of $\sigma$.

The fibre at $e$ has a single vertex, and $D_\pi$ is its complement. There the universal matrix has rank one, so
\[
      \mathcal N=\coker\big(\OO(-1)^{\oplus2}
             \xrightarrow{M}(\pi^*\LL)^{\oplus2}\big)\big|_{D_\pi}
\]
is a line bundle. We use the detector of Section~1 for $(\pi,\mathcal N)$. After trivializing $\LL$ and passing to the chart $\lambda=1$, both vector bundles in this presentation are trivial, so the detected bundle is the cokernel of the corresponding matrix on the smooth fibre.

\tagline{Test scheme.} Trivialize $\LL$ on an affine neighbourhood $E^\circ$ of $e$ where $\sigma$ is given by an \'etale function $s:E^\circ\to\A^1$ with $s^{-1}(0)=\{e\}$. Write
\[
    f=x^4+z^4-y^4,\qquad
    U=\A^3_{x,y,z}\times_{f,\A^1,s} E^\circ ,
    \qquad h:U\longrightarrow E .
\]
Take the connected component containing $o=(0,0,0,e)$ if necessary. The fibre product is affine and \'etale over $\A^3$. Its chosen component is open and closed, hence affine and smooth of dimension three. A connected regular scheme has only one irreducible component, so $U$ is integral. The fibre $D=h^{-1}(e)$ is the entire quartic cone $f=0$, since this fibre is connected and contains $o$. The differential of $f$ vanishes on $D$ only at $o$, hence $D_h=D\setminus\{o\}$.

In the chart $\lambda=1$, a map to $X$ lying over $h$ is specified by a matrix of determinant $f$. The same description works on every scheme over $U$. We will produce a path after sheafifying components by choosing such matrices on two members of a Nisnevich cover.

\newpage
\partitle{3. A section after Nisnevich sheafification}
Let $Y=U\times\A^1_t$, $Y^*=(U\setminus\{o\})\times\A^1_t$. Define $W\to Y$ by
\[
 w^4=1+t^4z^4,\qquad w\ne0,
\]
and remove the three closed subsets where $z=0$ and $w$ is a fourth root of unity other than $1$. This is a separated \'etale map and is an isomorphism over $\{o\}\times\A^1$. Thus $\{Y^*\to Y,W\to Y\}$ is a Nisnevich cover.

On $Y^*$ take $M_*=\operatorname{diag}(1,f)$. On $W$ put
\[
 a=tz^2,\qquad b=zw,\qquad Q(r,c)=(r+c)(r^2+c^2),
 \qquad M_t=\begin{pmatrix} x-a&Q(y,b)\\ y-b&Q(x,a)\end{pmatrix}.
\]
The identities $(r-c)Q(r,c)=r^4-c^4$ and $b^4-a^4=z^4$ give
\[
    \det M_t=x^4-a^4-y^4+b^4=f.
\]
These matrices give genuine morphisms to $X$ in the chart $\lambda=1$.

\tagline{Agreement.} On $W\times_Y Y^*$ the entries of $M_t$ have no common zero. Indeed a common zero implies $x=a$, $y=b$, then $4a^3=4b^3=0$, hence $x=y=z=0$ since $w$ is a unit. This is the point $o$ on $U$. Locally in the Zariski topology some entry is a unit. Signed exchanges and elementary row and column operations move a unit pivot $u$ to the top left and reduce the matrix to $\operatorname{diag}(u,f/u)$, preserving the determinant. To scale it to $\operatorname{diag}(1,f)$, use
\[
 w(u)=
 \begin{pmatrix}1&u\\0&1\end{pmatrix}
 \begin{pmatrix}1&0\\-u^{-1}&1\end{pmatrix}
 \begin{pmatrix}1&u\\0&1\end{pmatrix}
 =\begin{pmatrix}0&u\\-u^{-1}&0\end{pmatrix},
 \qquad
 w(u^{-1})w(-1)=\operatorname{diag}(u^{-1},u).
\]
Left multiplication by the latter matrix gives the desired scaling. Each elementary operation gives an $\A^1$-homotopy by scaling its off-diagonal parameter. Throughout, the determinant stays $f$. These homotopy chains are defined on a Zariski cover, since the pivot may depend on the open set. They give equality in the sheaf $F$ on the entire overlap; no chain on the entire overlap is asserted.

On $W\times_Y W$ the two pullbacks agree on the diagonal, which is open because $W\to Y$ is \'etale. They also agree over $Y^*$ by the preceding paragraph. These opens cover the self-intersection: over $\{o\}\times\A^1$ the map $W\to Y$ is an isomorphism, so its entire inverse image lies on the diagonal. The sheaf condition now gives
\[
                      \gamma\in F(U\times\A^1).
\]
Only the components were glued. A global matrix on $Y$ \emph{representing $\gamma$} would give a homotopy between its endpoints. More generally, the presheaf $P_X(V)=[V,X]_{\A^1}$ is $\A^1$-invariant, so a class in $P_X(Y)$ representing $\gamma$ would have equal endpoints. Section~4 rules this out.

\tagline{Parameter sections.} Write $\gamma_c=i_c^*\gamma$. All these sections restrict on $U^*=U\setminus\{o\}$ to the class of $\operatorname{diag}(1,f)$. We next show that their germs at $o$ are pairwise distinct.

\newpage
\partitle{4. Separation by a length calculation}
Fix $r\ne s$ in $\CC$ and suppose that $(\gamma_r)_o=(\gamma_s)_o$. Put $W_u=W\times_Y(U\times\{u\})$ for $u=r,s$. The fibre product $W_r\times_U W_s$ has a distinguished point over $o$ with both roots equal to $1$. On this common pointed Nisnevich neighbourhood both sections are represented by actual maps. Equality of their germs gives equality in $F$ on a further pointed neighbourhood. By Section~1, after another pointed Nisnevich refinement $(V,v)\to(U,o)$, the two detected line bundles are isomorphic on
\[
                  (V\times_U D)\setminus(V\times_U\{o\}).
\]
Set
\[
 A=\OO_{V,v},\qquad R=A/(f),\qquad S=\Spec R,\qquad S^*=S\setminus\{v\}.
\]
The map $V\to\A^3$ is \'etale at $v$, so $A$ is a regular local ring of dimension three, with parameters $x,y,z$ and residue field $\CC$. The inverse image of $o$ in $\Spec A$ is its closed point. For $u=r,s$, the root $w_u\in A$ satisfies $w_u^4=1+u^4z^4$ and $w_u(v)=1$. By the trivializations of Section~2, the detected line bundle on $S^*$ is the cokernel $L_u$ of $M_u$. Thus $L_r\simeq L_s$.

\tagline{Recovering the modules.} Put $B_u=\coker_A M_u$. Since $\det M_u=f\ne0$ in the domain $A$, the adjugate identity gives both injectivity of $M_u$ and $fB_u=0$. Hence
\[
       0\longrightarrow A^2\xrightarrow{\ M_u\ }A^2
         \longrightarrow B_u\longrightarrow0
\]
is exact, and $B_u$ is an $R$-module. The depth lemma gives $\operatorname{depth}_A B_u\ge2$. If $\mathfrak m$ is the maximal ideal of $A$, then $H^0_{\mathfrak m}(B_u)=H^1_{\mathfrak m}(B_u)=0$. The punctured-spectrum exact sequence \cite[Tags 0AVZ and 0BK0]{stacks}
\[
 0\longrightarrow H^0_{\mathfrak m}(B_u)\longrightarrow B_u
 \longrightarrow\Gamma(\Spec A\setminus\{v\},\widetilde B_u)
 \longrightarrow H^1_{\mathfrak m}(B_u)\longrightarrow0
\]
therefore identifies
\[
       B_u\simeq\Gamma(\Spec A\setminus\{v\},\widetilde B_u)
             =\Gamma(S^*,L_u).
\]
The last equality holds because $fB_u=0$ and the restriction of $\widetilde B_u$ is the pushforward of $L_u$ along the closed immersion $S^*\hookrightarrow\Spec A\setminus\{v\}$. Consequently $L_r\simeq L_s$ implies $B_r\simeq B_s$ as $A$-modules.

\tagline{Distinguishing the modules.} Compare their presentations over the same Artin quotient
\[
               T=A/(x-rz^2,\ y-z,\ z^3)\simeq\CC[z]/(z^3).
\]
Indeed $x-rz^2,y-z,z$ form a regular system of parameters. The quotient by the first two is a discrete valuation ring with uniformizer $z$ and residue field $\CC$; successive reduction modulo $z$ gives the displayed identification after imposing $z^3=0$. For both indices $u$, the factor $w_u^3+w_u^2+w_u+1$ is a unit, so factoring $w_u^4-1=u^4z^4$ gives $w_u-1\in(z^4)$. In $T$ we thus have $w_u=1$ and
\[
 Q(y,zw_u)=4z^3=0,\qquad
 Q(x,uz^2)=(r+u)(r^2+u^2)z^6=0.
\]
The two matrices reduce to
\[
 \overline M_r=\begin{pmatrix}0&0\\0&0\end{pmatrix},\qquad
 \overline M_s=\begin{pmatrix}(r-s)z^2&0\\0&0\end{pmatrix}.
\]
Cokernels commute with base change. Since $r-s$ is a nonzero scalar, $B_r\otimes_A T\simeq T^2$ has length $6$, whereas $B_s\otimes_A T\simeq T/(z^2)\oplus T$ has length $5$. This contradicts $B_r\simeq B_s$.

The quotient $T$ compares recovered coherent modules; no evaluation of the motivic sheaf on a non-smooth scheme is involved. The comparison works on every pointed refinement, proving injectivity of $c\mapsto(\gamma_c)_o$ and, in particular, $\gamma_0\ne\gamma_1$. \hfill$\square$

\newpage
\partitle{5. Consequences and the role of sheafification}
\tagline{A smooth affine target.} All the local maps and elementary homotopies of Section~3 land in
\[
 X^\circ=\pi^{-1}(E^\circ)\cap\{\lambda\ne0\}
       \simeq\{(q,M)\in E^\circ\times\A^4\mid\det M=s(q)\}.
\]
This is a nonempty affine open of the smooth integral fourfold $X$. The same descent therefore gives a section $\gamma^\circ\in\comp(X^\circ)(U\times\A^1)$ whose image under the inclusion is $\gamma$. Equality of two parameter germs for $\gamma^\circ$ would imply equality for $\gamma$, so the theorem and its stronger stalk assertion also hold for $X^\circ$.

\tagline{Field-valued restrictions.} Every $\gamma_c$ has the same restriction on $U^*=U\setminus\{o\}$. At $o$, all the matrices $M_c$ are zero in the chart $\lambda=1$, so the sections also have the same restriction there. Hence any field-valued point of $U$ gives the same restriction for every $\gamma_c$. For fields not of finite type as schemes, restrictions are understood through the usual filtered-colimit extension from smooth models. This does not identify their Nisnevich germs, which retain information on whole pointed neighbourhoods of $o$.

\tagline{Why the homotopy chains remain local.} Let $P_X(V)=[V,X]_{\A^1}$. A homotopy chain between the two maps on the entire overlap $W\times_Y Y^*$ would imply equality in $P_X(U^*)$ after restriction along $t=0,w=1$. The detector would then identify the cokernel line bundle of $M_0$ on $D\setminus\{o\}$ with the trivial cokernel bundle of $\operatorname{diag}(1,f)$.

This is impossible even on the punctured local fibre. Take $A=\OO_{U,o}$, $R=A/(f)$ and $B_0=\coker_A M_0$ with $w_0=1$. The recovery argument of Section~4 applies to $B_0$ and to $R$, using $0\to A\xrightarrow{f}A\to R\to0$ for the latter. Triviality of the line bundle would imply $B_0\simeq R$. But all entries of $M_0$ lie in the maximal ideal $\mathfrak m$ of $A$, so
\[
       \dim_{\CC}(B_0/\mathfrak m B_0)=2,
       \qquad \dim_{\CC}(R/\mathfrak m R)=1.
\]
Thus the elementary reductions require a cover. The section $\gamma$ exists in $a_{\Nis}P_X(Y)$, and Section~4 shows that it has no representative in $P_X(Y)$.

\newpage
\partitle{Appendix A. The geometric obstruction on the double curve}
We give a second proof of separation for the parameters $0$ and $1$. Take the common pointed neighbourhood $(V,v)$ and the local schemes $S=\Spec(A/(f))$, $S^*=S\setminus\{v\}$ from the beginning of Section~4, without using its length calculation. Denote the chosen roots by $w_i$ for $i=0,1$, so $w_i^4=1+i^4z^4$ and $w_i(v)=1$.

The plane quartic $C=\{X^4+Z^4-Y^4=0\}\subset\PP^2$ is smooth by the Jacobian criterion and irreducible by B\'ezout's theorem. Its affine cone $D$ is an integral hypersurface with an isolated singularity, hence normal by Serre's criterion. Normality is preserved by the essentially \'etale base change to $S$, so $S$ is integral and normal.

On $S^*$ the cokernel of $M_i$ identifies with the ideal
\[
              I_i=(x-iz^2,\ y-zw_i).
\]
Indeed the row $(-(y-zw_i),x-iz^2)$ annihilates $M_i$ on $D$ and maps its cokernel onto $I_i$. This is an isomorphism since it is generically an isomorphism and its source is invertible, hence torsion-free, on the integral scheme $S^*$. In $A$, the elements $x-iz^2,y-zw_i,z$ form a regular system of parameters, and $f$ belongs to the ideal of the first two. Thus $(A/(f))/I_i$ is a regular local ring of dimension one with parameter $z$: the curve defined by $I_i$ has a single reduced branch.

\tagline{The exceptional thickening.} Blow up $S$ at $v$ to get $\widetilde S$, with exceptional curve $C$. The blow-up of the original cone is the total space of $\OO_C(-1)$, as follows by recording the projective direction of a point of the cone. Blow-up commutes with the flat base change to $S$, and the resulting map to the original blow-up is essentially \'etale. Thus $\widetilde S$ is regular and $\OO_C(C)=\OO_C(-1)$.

To identify the doubled exceptional curve after this base change, put $R_0=\OO_{D,o}$ with maximal ideal $\mathfrak m_0$. The pointed essentially \'etale map $R_0\to R=A/(f)$ has the same residue field, and $\mathfrak m_0R=\mathfrak m_R$. Formal \'etaleness gives
\[
               R_0/\mathfrak m_0^2\simeq R/\mathfrak m_R^2.
\]
Write $\widetilde D_0=\operatorname{Bl}_{\mathfrak m_0}\Spec R_0$, the localization of the original blow-up. Its extended vertex ideal is $\OO(-C)$, so the double exceptional divisor is the fibre product
\[
       2C_0=\widetilde D_0\times_{\Spec R_0}\Spec(R_0/\mathfrak m_0^2).
\]
After base change to $S$, the corresponding fibre product uses $R/\mathfrak m_R^2$, which is the same ring. Thus $2C\simeq2C_0$. On the total space of $\OO_C(-1)$, projection to $C$ splits this doubled zero section, giving
\[
           \OO_{2C}=\OO_C\oplus\OO_C(1)
           \quad\text{with square-zero second summand.}
\]
The positive twist is the conormal bundle, dual to the normal bundle $\OO_C(-1)$.

\tagline{The strict transforms.} Let $\Gamma_i$ be the strict transform of the curve cut out by $I_i$. Its direction is $[iz:w_i:1]$, so it meets $C$ only at $P=[0:1:1]$. In the chart $\xi=x/z$, $\eta=y/z$, the functions $z,\xi$ form regular parameters at $P$, since $4\eta^3$ is a unit. The identity
\[
        (\eta-w_i)(\eta+w_i)(\eta^2+w_i^2)=\xi^4-i^4z^4
\]
shows that $\eta-w_i$ is divisible by $\xi-iz$ near $P$, since the other two factors on the left are units. Consequently
\[
                    I_i\OO_{\widetilde S}=z(\xi-iz)
\]
there. Removing the exceptional factor gives the equation $\xi-iz=0$ of $\Gamma_i$. Both strict transforms meet $C$ transversely at $P$.

If $I_0\simeq I_1$ on $S^*$, the line bundle $\OO(\Gamma_1-\Gamma_0)$ is trivial off $C$, where $I_i$ identifies with $\OO(-\Gamma_i)$. A rational trivialization then gives $\OO(\Gamma_1-\Gamma_0)\simeq\OO(mC)$ for an integer $m$, since $C$ is the only exceptional prime divisor. Both curves restrict to $P$ on $C$, whereas $\deg\OO_C(C)=-4$. Restriction to $C$ therefore gives $0=-4m$, forcing $m=0$ and triviality of the line bundle.

\tagline{The nonzero principal part.} On $2C$, use a sufficiently small neighbourhood of $P$ where the equations above hold and $\xi$ has no other zero, together with the complement of $P$. The transition function of $\OO(\Gamma_1-\Gamma_0)$, up to inversion, is
\[
                      \frac{\xi-z}{\xi}=1-\frac z\xi .
\]
The splitting $\OO_{2C}^\times\simeq\OO_C^\times\times\OO_C(1)$ sends $a(1+u)$ to $(a,u)$ for a unit $a$ and nilpotent $u$. Thus we obtain the class of the principal part $\pm z/\xi$ in the direct summand $H^1(C,\OO_C(1))$ of $\Pic(2C)$. Here $z$ frames the conormal bundle and $\xi$ is a uniformizer at $P$, so the principal part is nonzero.

Adjunction gives $\OO_C(1)\simeq\omega_C$ and $g(C)=3$. Riemann--Roch gives $h^0(\omega_C(P))=h^0(\omega_C)=3$, so in the sequence
\[
 0\longrightarrow\omega_C\longrightarrow\omega_C(P)
   \longrightarrow\omega_C(P)/\omega_C\longrightarrow0
\]
the connecting map from the space of simple principal parts to $H^1(C,\omega_C)$ is injective. The class of $\pm z/\xi$ is therefore nonzero. This contradicts triviality and proves $(\gamma_0)_o\ne(\gamma_1)_o$. \hfill$\square$

\renewcommand{\refname}{\sffamily\color{ink}Bibliography}

\end{document}